\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{%
  \IfFileExists{newtxmath.sty}{%
    \usepackage{newtxtext,newtxmath}%
  }{
\usepackage{txfonts}
\PackageWarningNoLine{C183}{Review PDF uses TX/Nimbus Roman fallback; newtx unavailable}
\ifdefined\pdfmapline
  \pdfmapline{=rtxptmr NimbusRomNo9L-Regu "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmr8a.pfb}
  \pdfmapline{=rtxptmri NimbusRomNo9L-ReguItal "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmri8a.pfb}
  \pdfmapline{=rtxptmb NimbusRomNo9L-Medi "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmb8a.pfb}
  \pdfmapline{=rtxptmbi NimbusRomNo9L-MediItal "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmbi8a.pfb}
\fi
}%
}{
\usepackage{txfonts}
\PackageWarningNoLine{C183}{Review PDF uses TX/Nimbus Roman fallback; newtx unavailable}
\ifdefined\pdfmapline
  \pdfmapline{=rtxptmr NimbusRomNo9L-Regu "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmr8a.pfb}
  \pdfmapline{=rtxptmri NimbusRomNo9L-ReguItal "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmri8a.pfb}
  \pdfmapline{=rtxptmb NimbusRomNo9L-Medi "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmb8a.pfb}
  \pdfmapline{=rtxptmbi NimbusRomNo9L-MediItal "TeXBase1Encoding ReEncodeFont" <tx8r.enc <utmbi8a.pfb}
\fi
}

\ifdefined\pdfglyphtounicode
  \pdfglyphtounicode{parenleftbig}{0028}
  \pdfglyphtounicode{parenrightbig}{0029}
  \pdfglyphtounicode{bracketleftbig}{005B}
  \pdfglyphtounicode{bracketrightbig}{005D}
\fi
\usepackage{microtype}
\usepackage{flushend}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Conditional thermal phase odds in a compensated Ising model},pdfauthor={Mark Gladden},pdfsubject={C183 / A62U10-003; private Ultra Pass B final refinement}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\Pois}{Poisson}
\DeclareMathOperator{\sech}{sech}
\DeclareMathOperator{\atanh}{atanh}
\DeclareMathOperator{\logistic}{logistic}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\cA}{\mathcal A}
\newcommand{\cN}{\mathcal N}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\title{Conditional thermal phase odds\\in a compensated Ising model}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{26 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
A magnetic field can sum to zero in every row and still give unequal thermal weights to positive and negative magnetization. We study this preference in a periodic square Ising model whose field is the horizontal difference of independent binary marks of fixed strength. The observable is the logarithm of the actual strict magnetization-sector partition ratio. Measuring every field magnitude determines the marks up to one orientation per row. In a joint low-temperature and large-volume limit with $\log L=O(\beta)$ and $4\lceil\beta^2\rceil<L$, the residual log odds converge to a conditional Gaussian law for each fixed bounded continuous test, in mean over the observed magnitudes. At local mark bias $(2p_L-1)\sqrt L\to\rho$ and thermal scale $Lk_2\to\ell$, its variance parameter is $\ell^2q(\rho)/16$, where $q$ is the classical binary-input Gaussian-channel mean-square error. The center is an explicit conditional expectation of a cubic current, not an assumed conditional mean of the Gibbs log odds. Two companion limits identify the unconditional Gaussian scale for varying bias and a symmetric Skellam law at the thermal quantum when positive marks become rare. Separate analytic results describe the observable Gaussian center, asymptotically optimal prediction of the heavier sector, and two protocols with identical magnitudes and two-point covariances whose fluctuation widths differ at nonfair bias. The three principal cold limits have separately scoped internal Lean evidence; the analytic consequences and historical finite checks have distinct scope.
\end{abstract}
\vspace{0.6em}
\begin{center}\footnotesize Private manuscript for review. The scope of the supplied formal evidence is specified in Section~\ref{sec:formal}.\end{center}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}

Consider a ferromagnet in which each local magnetic source is accompanied by an opposite source at a neighboring site. The fully aligned positive and negative spin configurations then have the same field energy. Their thermal neighborhoods need not have the same partition weight. A second question arises if an observer measures the strength of every local field but not its sign: how much of the resulting phase preference can that observer recover?

The thermal mechanism has a direct predecessor. Schwartz, Villain, Shapir, and Nattermann identified an entropically generated effective random field in systems with anticorrelated disorder~\cite{schwartz1993}. Nattermann's dimer-pair calculation~\cite[Sec.~2.2, Eqs.~(9)--(11)]{nattermann1997} exhibits such a preference already in the single-spin term of its low-temperature expansion. In the binary-gradient model studied here, the complete singleton sum cancels exactly. Vertical dominoes instead generate the first surviving term. The contribution of this paper is the strict-sector limit and its conditional information content for that specified model; the thermal mechanism itself is established prior work.

The marks in our model are independent, but the physical fields are their differences. The field vanishes at zero Fourier momentum and sums to zero exactly, sample by sample. A bias in the mark law does not introduce a uniform applied field. It instead changes what an unsigned field map reveals about its hidden row orientations. At a bias of order $L^{-1/2}$, the information available about each row has a nontrivial limit. The unresolved orientations collectively produce a conditional Gaussian fluctuation of the actual strict-sector log odds.

The scalar function in that limit is already familiar from estimation theory. The posterior mean and mean-square error of an equiprobable binary input in Gaussian noise are treated explicitly by Guo, Shamai, and Verd\'u~\cite[Sec.~II-A, Eqs.~(16)--(17)]{guo2005}. Our result identifies this function in a finite Ising observation problem; it does not introduce a new Gaussian-channel identity. At fixed ordered temperature with free boundaries, Chatterjee compares Gibbs mean magnetization with a Gaussian-controlled hyperbolic-tangent expression. The site fields are i.i.d.\ centered unit-variance variables with a moment generating function finite near zero, multiplied by $h/\sqrt N$~\cite[Eq.~(2.1), Thm.~2.3 and Eq.~(2.6)]{chatterjee2024}. Here the microscopic field strength stays fixed, compensation removes the linear bulk response, and the uncertainty is conditioned on all field magnitudes. The temperature, boundary condition, and observation model are therefore material to the comparison.

We first state the conditional theorem and then derive the thermal current and its three limiting regimes. We separate the inference consequences and same-magnitude control from the formal scope of the cold limits.

\section{Model, observable, and scales}\label{sec:model}

Let $\Lambda_L=(\Z/L\Z)^2$, with $L\ge4$, and write $e_1=(1,0)$ and $e_2=(0,1)$. At every horizontal left endpoint $i\in\Lambda_L$, place a mark $\eta_i\in\{-1,+1\}$. Under $\Prob_p$ the marks are independent with $\Prob_p(\eta_i=+1)=p$. Define
\begin{equation}\label{eq:field}
h_i=\lambda(\eta_i-\eta_{i-e_1}),\qquad 0<\lambda<J.
\end{equation}
For spin configurations $\sigma\in\{-1,+1\}^{\Lambda_L}$ the Hamiltonian is
\begin{equation}\label{eq:hamiltonian}
H_\eta(\sigma)=-J\sum_{\langle i,j\rangle}\sigma_i\sigma_j
-\sum_i h_i\sigma_i,
\end{equation}
where each undirected nearest-neighbor bond is counted once. There is no additional uniform field. The Gibbs weight is $e^{-\beta H_\eta(\sigma)}$.

Write $M(\sigma)=\sum_i\sigma_i$ and
\begin{equation}\label{eq:strict}
\begin{aligned}
Z_+(\eta)&=\sum_{M(\sigma)>0}e^{-\beta H_\eta(\sigma)},\\
Z_-(\eta)&=\sum_{M(\sigma)<0}e^{-\beta H_\eta(\sigma)},\\
B_{\beta,L}(\eta)&=\log\frac{Z_+(\eta)}{Z_-(\eta)}.
\end{aligned}
\end{equation}
Both partition sums are positive. A zero-magnetization configuration belongs to neither. In particular,
\begin{equation}\label{eq:logistic}
\logistic(B_{\beta,L})
=\frac{Z_+}{Z_++Z_-}
=\mu_{\beta,\eta}(M>0\mid M\ne0).
\end{equation}
At finite $L$, this need not equal $\mu_{\beta,\eta}(M>0)$.

The Gibbs measure is evaluated at a fixed disorder sample. Every expectation $\E_p$, conditional expectation, and convergence in law below concerns repeated samples of the marks unless a Gibbs expectation is explicitly indicated. Predicting the sign of $B$ means identifying the heavier strict sector. It is a different task from predicting the magnetization of a spin configuration sampled from the Gibbs measure.

Set
\begin{equation}\label{eq:parameters}
\mu=2p-1,\qquad u=p(1-p),\qquad N=L^2.
\end{equation}
We reserve $\mu$ without a subscript for the mark mean in formulas involving the prior; the Gibbs law always carries subscripts. The exact thermal coefficient is
\begin{equation}\label{eq:quantum}
k_2(\beta)
=2e^{-12\beta J}\{\sinh(8\beta\lambda)-2\sinh(4\beta\lambda)\}.
\end{equation}
It is positive for $\beta>0$ and
\begin{equation}\label{eq:activation}
k_2(\beta)\sim e^{-\beta E_2},
\qquad E_2=12J-8\lambda>0.
\end{equation}
The field amplitude $\lambda$ stays fixed in these limits.

For a common analytic setting, all cold results use
\begin{equation}\label{eq:cold-window}
\begin{gathered}
\beta\longrightarrow\infty,\qquad L\longrightarrow\infty,\\
\log L\le K_0\beta,\qquad 4R_\beta<L,\qquad
R_\beta=\lceil\beta^2\rceil
\end{gathered}
\end{equation}
eventually, for a fixed finite $K_0$. For the conditional result, $\beta=\beta_L$ is indexed by the side length. For the two unconditional results, $L=L(\beta)$ is indexed by inverse temperature. The Gaussian and rare proof packets allow the weaker cutoff $2R_\beta<L$; using \eqref{eq:cold-window} here is a restriction of their scope.

These conditions have different roles. The polynomial cutoff permits enhanced cluster bounds; $4R_\beta<L$ gives compact lifts and suppresses wrong-sign short families; the logarithmic volume bound controls both the pressure fluctuations and the number of possible long walls. Constants may depend on fixed $J,\lambda,K_0$; no uniformity as $\lambda$ approaches $0$ or $J$ is asserted. In the local-bias regime with $\ell>0$, \eqref{eq:activation} and $Lk_2\to\ell$ imply $\beta_L=(\log L-\log\ell)/E_2+o(1)$, so this joint window is feasible. The full assumptions remain in force when $\ell=0$ and in the rare regime.

\begin{table*}[t]
\centering\small
\begin{tabularx}{\textwidth}{@{}p{0.18\textwidth}p{0.29\textwidth}X@{}}
\toprule
Experiment & Additional scaling & Conclusion and interpretation\\
\midrule
Local-bias observation
& $(2p_L-1)\sqrt L\to\rho$, $Lk_2\to\ell$
& Conditional bounded-test convergence of $B-U_L$ to $\cN(0,\ell^2q(\rho)/16)$, averaged over the actual magnitude data.\\
Varying-bias Gaussian
& $2Lk_2[p(1-p)]^{3/2}\to s>0$
& $B\Rightarrow\cN(0,s^2)$; the bias may approach either endpoint or oscillate.\\
Rare positive marks
& $p\to0$, $L^2p^3\to\tau>0$
& $B/k_2\Rightarrow P_+-P_-$, with independent $P_\pm\sim\Pois(2\tau)$; unscaled $B\to0$ in disorder probability.\\
\bottomrule
\end{tabularx}
\caption{Three distinct limiting experiments in the same homogeneous mark model, all subject to \eqref{eq:cold-window}. The observation theorem and the two unconditional limits have separate supplied Lean statements. Their scopes are not combined by the table.}\label{tab:regimes}
\end{table*}

\section{Unsigned observations and the main theorem}\label{sec:main}

\subsection{The thermal current}

For one plaquette, use the mark labels
$a=\eta_{x-1,y}$, $b=\eta_{x-1,y+1}$,
$c=\eta_{x,y}$, and $d=\eta_{x,y+1}$.
Define
\begin{equation}\label{eq:current}
\begin{aligned}
v(a,b,c,d)&=\one_{\{a=b=1,\ c=d=-1\}}\\
&\quad-\one_{\{a=b=-1,\ c=d=1\}},\\
V_L(\eta)&=\sum_{x,y}v(a,b,c,d).
\end{aligned}
\end{equation}
Thus positive current means a transition from a positive left column pair to a negative right column pair. This convention fixes the sign of \eqref{eq:quantum} in the approximation $B\simeq k_2V_L$.

The data consist of every magnitude:
\begin{equation}\label{eq:data}
\cA_L=\sigma\bigl((|h_{x,y}|)_{x,y\in\Lambda_L}\bigr).
\end{equation}
Define the data-measurable center
\begin{equation}\label{eq:center}
U_L=k_2(\beta_L)\E_{p_L}[V_L\mid\cA_L].
\end{equation}
This is a conditional expectation of the current. We do not identify it with $\E_{p_L}[B_{\beta_L,L}\mid\cA_L]$.

\begin{theorem}[Conditional strict-sector log odds]\label{thm:conditional}
Fix $J,\lambda$ with $0<\lambda<J$. Suppose the side-indexed schedule satisfies \eqref{eq:cold-window}, $0<p_L<1$ eventually, and
\begin{equation}\label{eq:local-bias}
(2p_L-1)\sqrt L\to\rho\in\R,\qquad
Lk_2(\beta_L)\to\ell\in[0,\infty).
\end{equation}
Let
\begin{equation}\label{eq:q}
q(\rho)=\E_{Z\sim\cN(\rho,1)}\sech^2(\rho Z).
\end{equation}
For every bounded continuous $f:\R\to\R$,
\begin{equation}\label{eq:main}
\begin{split}
\E_{p_L}\bigg|
&\E_{p_L}\!\left[f(B_{\beta_L,L}-U_L)\mid\cA_L\right]\\
&-\int_{\R}f(z)\,\cN(0,\ell^2q(\rho)/16)(dz)
\bigg|\longrightarrow0.
\end{split}
\end{equation}
\end{theorem}

The outer expectation gives convergence in mean over the actual data distribution for each fixed bounded continuous test. The statement makes no uniform claim over magnitude maps and no almost-sure claim along a common infinite realization. For $\ell>0$, this is not total-variation convergence: each finite-volume posterior is atomic, whereas the limiting Gaussian is not. The case $\ell=0$ is allowed. For finite $\rho$, $q(\rho)>0$ and $q(0)=1$.

To identify the normalization in \eqref{eq:q}, let $X$ be a fair sign, let $G\sim\cN(0,1)$ be independent, and set $Y=\rho X+G$. Then
\[
\E[X\mid Y]=\tanh(\rho Y),\qquad
q(\rho)=\E\Var(X\mid Y).
\]
This is the binary-input Gaussian-channel mean-square error at signal-to-noise ratio $\rho^2$~\cite[Sec.~II-A, Eqs.~(16)--(17)]{guo2005}. Symmetry makes the mixture expectation equal to \eqref{eq:q}. The finite magnitude array is not assumed to be a Gaussian channel; its exact conditional law below produces that scalar limit.

\subsection{Exact fibers of the magnitude map}\label{sec:fibers}

The ratio $|h_{x,y}|/(2\lambda)$ is either zero or one. It records whether $\eta_{x,y}$ and $\eta_{x-1,y}$ agree. In each row choose the unique compatible representative $a_{x,y}$ with $a_{0,y}=1$ and propagate these agreement bits. Periodicity is automatic for data generated by a mark configuration. Every compatible configuration has the form
\begin{equation}\label{eq:row-orientation}
\eta_{x,y}=d_y a_{x,y},\qquad d_y\in\{-1,+1\}.
\end{equation}
There are exactly two choices in each row, including a constant row.

Put $\theta=\frac12\log[p/(1-p)]=\atanh\mu$ and
$S_y^a=\sum_xa_{x,y}$. The product Bernoulli prior gives the exact posterior
\begin{equation}\label{eq:posterior}
\Prob_p(d_y=d\mid\cA_L)
=\frac{e^{d\theta S_y^a}}{2\cosh(\theta S_y^a)}.
\end{equation}
The $L$ orientations are conditionally independent. This factorization uses the homogeneous independent prior, not only the geometry of the data fibers.

Define a row contribution using the actual marks:
\begin{equation}\label{eq:row-score}
\begin{split}
W_y=\frac18\sum_x(\eta_{x,y}-\eta_{x-1,y})
\big[&\eta_{x-1,y-1}\eta_{x,y-1}\\
&+\eta_{x-1,y+1}\eta_{x,y+1}\big].
\end{split}
\end{equation}
Rearranging the cubic plaquette terms gives $V_L=\sum_yW_y$. If $g_y$ is the same expression evaluated on the canonical representatives $a$, the neighboring pair products are orientation invariant, so $W_y=d_yg_y$. Consequently
\begin{equation}\label{eq:conditional-moments}
\begin{aligned}
\E_p[V_L\mid\cA_L]
&=\sum_y g_y\tanh(\theta S_y^a),\\
\Var_p(V_L\mid\cA_L)
&=\sum_y g_y^2\sech^2(\theta S_y^a).
\end{aligned}
\end{equation}
These identities hold at every finite size and do not invoke the cold limit. The exact Gibbs odds need not be linear in the orientations.

\section{Thermal origin of the current}\label{sec:thermal}

\subsection{A spatial selection rule}

Global mark complementation changes a biased Bernoulli prior. A spatial reflection supplies the relevant symmetry without changing that prior. For $t\in\Lambda_L$, set
$A_ti=t-i$ on mark indices and $T_tx=t+e_1-x$ on spin sites. If $(A_t\eta)_i=\eta_{A_ti}$, direct substitution gives
\begin{equation}\label{eq:reflection}
\begin{aligned}
h(A_t\eta)_x&=-h(\eta)_{T_tx},\\
B_{\beta,L}(A_t\eta)&=-B_{\beta,L}(\eta).
\end{aligned}
\end{equation}
The second identity follows by the spin bijection
$\sigma_x\mapsto-\sigma_{T_tx}$, which exchanges the two strict sectors.

\begin{proposition}[Two-mark conditional symmetry]\label{prop:symmetry}
For any finite $\beta$, homogeneous $0<p<1$, and any set $I$ of at most two mark sites, the conditional law of $B_{\beta,L}$ given $(\eta_i)_{i\in I}$ is symmetric about zero. In particular $\E_pB_{\beta,L}=0$. A constant mark configuration with at most two reversed marks has $B_{\beta,L}=0$ exactly.
\end{proposition}

\begin{proof}
Let $z_i=(1+\eta_i)/2$ and use the orthonormal product characters
$\chi_S=u^{-|S|/2}\prod_{i\in S}(z_i-p)$.
For every support $S$ of size zero, one, or two, some $A_t$ preserves $S$ setwise. Thus $\chi_S$ is unchanged and \eqref{eq:reflection} implies
$\E_p[\psi(B)\chi_S]=0$ for every bounded odd $\psi$.
Projection onto the characters supported in $I$ gives
$\E_p[\psi(B)\mid(\eta_i)_{i\in I}]=0$.
Odd differences of indicator functions imply symmetry of the conditional law. For the deterministic assertion, the empty set, a singleton, and a pair of reversed marks are each invariant under a suitable $A_t$.
\end{proof}

The product-character argument matters when the two specified marks have different values. Merely exchanging those sites would not preserve their assigned values.

\subsection{Exact cubic cancellation and variance}

The local score in \eqref{eq:current} has the polynomial representation
\begin{equation}\label{eq:local-polynomial}
8v=a+b-c-d+(a+b)cd-ab(c+d).
\end{equation}
The linear terms telescope when summed on the torus. Write $\eta_i=\mu+X_i$, with $\E_pX_i=0$. In the sum, the constant, linear, and quadratic terms all cancel, leaving
\begin{equation}\label{eq:cubic}
V_L=\frac18\sum_{x,y}
(X_aX_cX_d+X_bX_cX_d-X_aX_bX_c-X_aX_bX_d).
\end{equation}
The subscripts in \eqref{eq:cubic} denote the four corresponding sites, not mark values. For $L\ge4$ the $4L^2$ triples are distinct. Their products are orthogonal because the centered marks are independent, even though adjacent plaquettes share marks. Since $\E_pX_i^2=4u$,
\begin{equation}\label{eq:variance}
\E_pV_L=0,\qquad \Var_p(V_L)=4L^2u^3.
\end{equation}
This exact cubic factor is what permits a limit with $p$ approaching zero.

\subsection{From short contours to actual strict sectors}\label{sec:reduction}

A contour surrounding a nonwinding spin pocket has $p_1$ edges crossing horizontal primal bonds and $p_2$ crossing vertical ones. Its single-contour activity against either homogeneous exterior color has the energy lower bound
\begin{equation}\label{eq:contour-energy}
\underline E_\gamma=2(J-\lambda)p_1+2Jp_2.
\end{equation}
For a nonempty compact pocket, $p_1,p_2\ge2$. The singleton contribution to the difference of the two short-contour log partition sums cancels exactly: $\sinh(2\beta h_i)$ is proportional to the binary difference $\eta_i-\eta_{i-e_1}$. The translated horizontal-domino contribution also cancels exactly, as shown in Appendix~\ref{app:coefficient}. The next surviving one-occurrence contribution comes from vertical dominoes and equals $k_2V_L$.

Remove the parity pockets of every short component from a spin configuration with no long wall. Its remaining background is one of the two homogeneous signs $s\in\{+,-\}$. Let $\mathcal C_s$ be that family, with the contour convention in Appendix~\ref{app:thermal}, and define its normalized real weight
\begin{equation}\label{eq:empty-family}
\Xi_s=e^{-2\beta JN}\sum_{\sigma\in\mathcal C_s}e^{-\beta H_\eta(\sigma)},
\qquad F_{\beta,L}=\log\frac{\Xi_+}{\Xi_-}.
\end{equation}
The normalization removes the common aligned-state weight and makes $\Xi_s\ge1$. The background sign defining $\mathcal C_s$ is not a magnetization constraint: its family may contain a wrong sign or a tie.

\begin{lemma}[Cold reduction]\label{lem:reduction}
Under \eqref{eq:cold-window}, there are positive constants $C,\delta$, independent of $p\in[0,1]$, such that, for all sufficiently large scale parameters,
\begin{equation}\label{eq:remainder}
\norm{F_{\beta,L}-k_2V_L}_{L^2(\Prob_p)}
\le CLu^{3/2}e^{-\beta(E_2+\delta)}.
\end{equation}
On any such family for which $F_{\beta,L}$ is tight, for every fixed $a>0$,
\begin{equation}\label{eq:strict-transfer}
B_{\beta,L}-F_{\beta,L}=o_{\Prob_p}(k_2^a).
\end{equation}
The Gibbs probability of $M=0$ tends to zero in disorder probability in these regimes.
\end{lemma}

Appendix~\ref{app:thermal} supplies the contour estimates and the strict-sector transfer. The estimate \eqref{eq:remainder} retains $u^{3/2}$ through third coordinate differences and spatial symmetry. A bias-independent variance bound would be insufficient at the rare endpoint. The transfer \eqref{eq:strict-transfer} also requires a tight auxiliary log ratio: an absolute probability error cannot be converted freely into an error in the logarithm of a very small sector weight.

The contour expansion uses the conventional absolute cluster and rooted-correlation estimates exemplified by Ueltschi~\cite[Theorem~1]{ueltschi2004}. The candidate-specific work is the energy cancellation, the bias-sensitive remainder, and the comparison with strict sign sectors.

\section{Gaussian and rare limits}\label{sec:limits}

\begin{theorem}[Two cold fluctuation regimes]\label{thm:unconditional}
Fix $0<\lambda<J$ and let $\beta\to\infty$, $L=L(\beta)$ satisfy \eqref{eq:cold-window}.

\emph{Gaussian regime.} If
\begin{equation}\label{eq:gaussian-scale}
s_\beta=2Lk_2[p(1-p)]^{3/2}\longrightarrow s\in(0,\infty),
\end{equation}
then
\begin{equation}\label{eq:gaussian}
B_{\beta,L}\Rightarrow\cN(0,s^2).
\end{equation}
No positive lower bound on $p$ or $1-p$, and no limit of $p$, is required.

\emph{One-sided rare regime.} If
\begin{equation}\label{eq:rare-scale}
p\longrightarrow0,\qquad L^2p^3\longrightarrow\tau\in(0,\infty),
\end{equation}
then
\begin{equation}\label{eq:rare}
\frac{B_{\beta,L}}{k_2}
\Rightarrow P_+-P_-,
\qquad P_+,P_-\ \text{independent }\Pois(2\tau).
\end{equation}
\end{theorem}

\begin{proof}
For the Gaussian case, the finite cubic expansion gives
\begin{equation}\label{eq:current-clt}
\frac{V_L}{2Lu^{3/2}}\Rightarrow\cN(0,1)
\quad\text{when }L^2u^3\to\infty.
\end{equation}
To see that the estimate is uniform in the bias, expand a fixed-order cumulant into tuples of local centered triple monomials. Disconnected overlap graphs make no contribution. There are $O_d(L^2)$ connected ordered $d$-tuples, including repetitions. Each nonzero moment product is $O_d(u^3)$: every centered mark in a nonzero block occurs at least twice, each of its higher absolute moments is $O_d(u)$, and a block contains at least three distinct marks. The normalized cumulants of order $d\ge3$ are therefore
$O_d((L^2u^3)^{1-d/2})$. Together with \eqref{eq:variance}, the method of moments yields \eqref{eq:current-clt}. Connected-overlap cumulants are a standard route to dependent-sum normal limits; see Janson~\cite{janson1988}.

The scale condition \eqref{eq:gaussian-scale} forces $L^2u^3\to\infty$ because $k_2\to0$. Equation~\eqref{eq:remainder}, divided by $s_\beta$, tends to zero. Thus $F_{\beta,L}$ is tight and \eqref{eq:strict-transfer} yields \eqref{eq:gaussian}.

For \eqref{eq:rare-scale}, write $\eta_i=-1+2Y_i$, where the $Y_i$ are independent Bernoulli$(p)$. The cancellation of degrees below three is algebraic and also holds about the constant background $-1$. Hence $V_L$ is the signed sum of occupied right-angle triples, with two positive and two negative shape orientations per plaquette. The sign assigned to each orientation is fixed by \eqref{eq:current}.

Let $C_+$ and $C_-$ count these positive and negative triples. Poisson approximation for local indicators is classical~\cite[Thm.~2]{arratia1989}; compare rare \emph{spin} patterns on a torus with a diverging negative field in Coupier~\cite[Thms.~1.2--1.3]{coupier2006}. Here the counts concern independent disorder marks, and the thermal comparison is a separate step. Their mixed falling factorial moments are dominated by disjoint placements, which converge to those of independent Poisson variables of mean $2\tau$. A connected group of at least two distinct overlapping triples requires at least four occupied marks. Its contribution is $O(L^2p^4)=o(1)$; the remaining connected components factor in the factorial-moment expansion. Thus $(C_+,C_-)$ has the claimed independent Poisson limit. By \eqref{eq:remainder},
$(F_{\beta,L}-k_2V_L)/k_2\to0$ in $L^2$, and $F_{\beta,L}=O_{\Prob_p}(k_2)$. The strict transfer at a power larger than one finishes \eqref{eq:rare}.
\end{proof}

The two limits describe different exposures. In the Gaussian regime the number of contributing cubic patterns diverges. In the rare regime the precursor $V_L$ is an integer-valued signed count, while the actual $B_{\beta,L}/k_2$ converges only weakly in this result. No exact integer support or total-variation conclusion for the scaled log odds is asserted. The unscaled log odds tend to zero in disorder probability, so the two strict sectors have asymptotically equal weight. The recorded rare theorem is one-sided ($p\to0$).

Under \eqref{eq:local-bias}, $u_L\to1/4$ and $s_\beta\to\ell/4$. This explains the factor $1/16$ in the main theorem. Theorem~\ref{thm:conditional} determines how this fluctuation divides after the full unsigned data are observed.

\section{Proof of the conditional theorem}\label{sec:conditional-proof}

\subsection{One row and the variance fraction}

Let $S_y=\sum_x\eta_{x,y}$, $w_y=W_y/\sqrt L$, and $z_y=S_y/\sqrt L$. With local bias as in \eqref{eq:local-bias},
\begin{equation}\label{eq:row-limit}
(w_y,z_y)\Rightarrow(G_0,Z),\qquad
G_0\sim\cN(0,1/16),\quad Z\sim\cN(\rho,1),
\end{equation}
and the two limiting variables are independent.

Each linear combination of $W_y$ and $S_y-\mu_LL$ is a sum over columns of bounded local functions involving three rows and two neighboring columns. Contributions at nonadjacent column blocks are independent, apart from the cyclic boundary. Connected-overlap counting bounds its cumulants of every fixed order by $O(L)$. Horizontal reflection changes $W_y$ to $-W_y$ and preserves $S_y$, so $\E W_y=\Cov(W_y,S_y)=0$. At $\mu_L=0$, the $4L$ distinct cubic monomials in $W_y$ have coefficients $\pm1/8$ and are orthogonal, giving $\Var(W_y)=L/16$. The finite set of contributing displacement covariances is polynomial in $\mu_L$, hence $\Var(W_y)/L\to1/16$. Also $\Var(S_y)/L\to1$. These facts prove \eqref{eq:row-limit}. The same counting gives uniform bounds on every fixed moment of $w_y$.

The data-measurable conditional variance may be expressed on the actual marks:
\begin{equation}\label{eq:variance-actual}
\Var(V_L\mid\cA_L)=\sum_yW_y^2\sech^2(\theta_LS_y).
\end{equation}
Although $W_y$ and $S_y$ change sign under a row orientation reversal, the summand does not. Since $\theta_L\sqrt L\to\rho$, uniform integrability and \eqref{eq:row-limit} give
\begin{equation}\label{eq:row-variance-limit}
\E\!\left[w_y^2\sech^2(\theta_LS_y)\right]\longrightarrow\frac{q(\rho)}{16}.
\end{equation}
Each summand depends on three rows. Nonoverlapping triples of rows are independent, and the uniform fourth-moment bound therefore implies a law of large numbers for their average. It follows that
\begin{equation}\label{eq:conditional-variance-limit}
k_2^2\Var(V_L\mid\cA_L)
\longrightarrow\frac{\ell^2q(\rho)}{16}
\end{equation}
in probability and in mean. This is a moment statement about the current, not about $B$.

\subsection{Conditional normality of the current}

Given $\cA_L$, the centered current is a sum of independent terms:
\begin{equation}\label{eq:cond-sum}
V_L-\E[V_L\mid\cA_L]
=\sum_yg_y\{d_y-\tanh(\theta_LS_y^a)\}.
\end{equation}
Each term has absolute value at most $2|W_y|$. The fourth-moment estimate gives
\begin{equation}\label{eq:max-row}
\Prob\!\left(\max_y|W_y|>\varepsilon L\right)
\le\frac{C}{\varepsilon^4L}\longrightarrow0.
\end{equation}
Together with \eqref{eq:conditional-variance-limit} and $Lk_2\to\ell$, this verifies conditional Lindeberg convergence. For $\ell>0$, suppose that some conditional bounded-test error failed to tend to zero in probability. Along a subsequence one could choose data fibers on which that error stays bounded below while the conditional variance tends to its stated limit and the largest scaled summand tends to zero. The ordinary deterministic triangular-array Lindeberg theorem on those chosen fibers is a contradiction. This proves conditional weak convergence in probability on the changing finite data spaces; it requires no chosen common infinite disorder realization. Boundedness of the test function upgrades convergence of the conditional test error to $L^1(\Prob_{p_L})$. If $\ell=0$, the scaled centered current's second moment tends to zero and the same conclusion follows directly.

\subsection{Transfer through the finite data fibers}

Lemma~\ref{lem:reduction} and \eqref{eq:variance} imply
\begin{equation}\label{eq:same-word}
B_{\beta_L,L}-k_2V_L\longrightarrow0
\quad\text{in disorder probability}.
\end{equation}
Write $X_L=k_2(V_L-\E[V_L\mid\cA_L])$ and $D_L=B_{\beta_L,L}-k_2V_L$. The second moments of $X_L$ are uniformly bounded. If $\omega_{f,K}(\delta)$ is the modulus of continuity of $f$ on $[-K-1,K+1]$, then, for $0<\delta<1$,
\begin{align*}
\E|f(X_L+D_L)-f(X_L)|
&\le\omega_{f,K}(\delta)\\
&\quad+2\|f\|_\infty\Prob(|X_L|>K)\\
&\quad+2\|f\|_\infty\Prob(|D_L|>\delta).
\end{align*}
First take $L\to\infty$, then $\delta\downarrow0$ and $K\to\infty$. This proves convergence to zero for every bounded continuous $f$, without imposing global uniform continuity. Conditional expectation contracts $L^1$, so
\begin{equation}\label{eq:test-transfer}
\begin{split}
\E\big|\,\E[&f(B-U_L)\\
&-f(k_2V_L-U_L)\mid\cA_L]\,\big|\to0.
\end{split}
\end{equation}
Combining this with conditional normality of the current proves Theorem~\ref{thm:conditional}. No moment bound for $B$ enters this transfer.

\section{Analytic consequences for inference}\label{sec:inference}

The results in this section use additional analytic arguments from the retained research. They are not included in the three formal endpoints described in Section~\ref{sec:formal}.

\subsection{Observable and unresolved Gaussian components}

\begin{corollary}[Joint Gaussian decomposition; analytic]\label{cor:joint}
Under Theorem~\ref{thm:conditional} with $\ell>0$, put $\sigma_*^2=\ell^2/16$. Then
\begin{equation}\label{eq:joint}
(U_L,B_{\beta_L,L}-U_L)\Rightarrow(G_{\rm obs},G_{\rm res}),
\end{equation}
where the two limiting variables are independent and centered, with
\begin{equation}\label{eq:split}
\Var G_{\rm obs}=\sigma_*^2(1-q(\rho)),\qquad
\Var G_{\rm res}=\sigma_*^2q(\rho).
\end{equation}
\end{corollary}

\begin{proof}
The observable center can also be written
$U_L=k_2\sum_yW_y\tanh(\theta_LS_y)$.
The normalized row summands
$w_y\tanh(\theta_LS_y)$ have mean zero by horizontal reflection, uniformly bounded moments, and dependence range two across rows. Only connected ordered row tuples contribute to a joint cumulant, and there are $O_r(L)$ such tuples at each fixed order $r$. Uniform fixed moments bound each contribution, so
\[
\kappa_r(U_L)=O_r\bigl((Lk_2)^rL^{1-r/2}\bigr)\to0,\qquad r\ge3.
\]
This argument uses dependence range two, not independence of adjacent rows. The law of total variance, \eqref{eq:variance}, and \eqref{eq:conditional-variance-limit} give
\[
\Var(U_L)=k_2^2\Var(V_L)
-k_2^2\E\Var(V_L\mid\cA_L)
\to\sigma_*^2(1-q).
\]
This proves the Gaussian limit for $U_L$, including its degenerate zero limit when $q=1$. For joint convergence, multiply the conditional characteristic-function convergence of the residual by $e^{itU_L}$, which is data measurable and has modulus one. The $L^1$ conditional convergence in Theorem~\ref{thm:conditional} makes the joint characteristic function factor in the limit.
\end{proof}

The variances in \eqref{eq:split} describe limiting normal variables and exact current quantities. The argument does not prove convergence of the second moment of $B$ or of its conditional variance.

\subsection{Predicting the heavier sector}

Let $\mathcal S_L$ be the largest success probability over all decision rules based on $\cA_L$ for predicting whether $B_{\beta_L,L}>0$ or $B_{\beta_L,L}<0$. When $B=0$, define the target by an independent fair tie-break. The conditional probability used by the optimal rule is a probability over the unknown disorder, not a Gibbs probability.

\begin{corollary}[Asymptotic decision accuracy; analytic]\label{cor:decision}
Under the assumptions of Corollary~\ref{cor:joint},
\begin{equation}\label{eq:success}
\mathcal S_L\longrightarrow
\frac12+\frac1\pi\arcsin\sqrt{1-q(\rho)}.
\end{equation}
\end{corollary}

\begin{proof}
For finite $\rho$ the residual limit has positive variance. Put $v=\sigma_*^2q(\rho)>0$. For any fixed threshold, continuous upper and lower approximations to its indicator and Theorem~\ref{thm:conditional} give conditional distribution-function convergence in probability. Choose a finite grid whose successive $\cN(0,v)$ probability increments, including its two tails, are at most $\varepsilon$. Convergence at the finitely many grid points and monotonicity then give
\begin{equation}\label{eq:conditional-cdf}
\sup_{t\in\R}\left|\Prob(B-U_L\le t\mid\cA_L)-\Phi(t/\sqrt v)\right|
\longrightarrow0
\end{equation}
in probability. This threshold-uniform approximation uses $\ell>0$ and is an additional analytic step, not the fixed-test statement of Theorem~\ref{thm:conditional}. It permits substitution of the random, data-measurable value $t=-U_L$. The posterior sign probability therefore equals
\[
\Phi\!\left(\frac{U_L}{\sigma_*\sqrt{q(\rho)}}\right)
+o_{\Prob}(1).
\]
The mass of any conditional atom is at most twice the supremum error in \eqref{eq:conditional-cdf}, because the target distribution function is continuous. Boundedness therefore also makes the unconditional tie probability tend to zero. The optimal success is the expectation of the larger of the two posterior sign probabilities. This is a bounded quantity, so the center limit in Corollary~\ref{cor:joint} suffices. The probability that $G_{\rm obs}$ and $G_{\rm obs}+G_{\rm res}$ have the same sign is the Gaussian angular probability \eqref{eq:success}; at $q=1$ its continuous value is $1/2$.
\end{proof}

The sign of $U_L$, with either choice at a tie, is asymptotically optimal; it need not be the exact finite-volume Bayes rule. The posterior for the fair-tie target differs from $\Phi(U_L/(\sigma_*\sqrt{q(\rho)}))$ by $o_{\Prob}(1)$, hence by $o(1)$ in mean because the discrepancy is bounded. Thresholding this approximate posterior at one half incurs regret at most twice the mean discrepancy.

At $p=1/2$, there is an exact finite-size statement. Global mark complementation preserves the conditional prior on each magnitude fiber and sends $B$ to $-B$. Thus every unsigned-data rule has success $1/2$, with the stated independent tie-break. A nonzero local bias gradually resolves the disorder orientation; it does not act as a uniform magnetic field.

\begin{figure}[t]
\centering
\includegraphics[width=\columnwidth]{magnitude_information.pdf}
\caption{The analytic magnitude-information curve. The solid curve is the unresolved fraction $q(\rho)$ in the conditional Gaussian variance parameter; the dashed curve is the limiting optimal success probability \eqref{eq:success}. These are evaluations of the stated formulas, not finite-torus simulations or a numerical verification of the limit theorems. The decision curve is an analytic consequence outside the supplied three Lean endpoints.}\label{fig:information}
\end{figure}

\subsection{Reconstruction at a known fixed bias}

There is also an elementary finite-size recovery bound, independent of temperature. If the known mean $\mu=2p-1$ is nonzero, orient every canonical row so that its sum has the sign of $\mu$; count a zero row sum as a possible failure. Hoeffding's bounded-sum inequality~\cite{hoeffding1963} and a union bound give
\begin{equation}\label{eq:recovery}
\Prob_p(\text{all marks recovered})
\ge1-L\exp(-L\mu^2/2).
\end{equation}
A separate Lean packet checks this finite error bound and vanishing failure at fixed known nonzero bias from the full magnitude data (Section~\ref{sec:formal}). Once the word is known, the Hamiltonian determines $B_{\beta,L}$ at any fixed temperature. This latter observation is an information statement, not a checked inference about computing the partition sums or an efficient algorithm.

The known prior matters. Neither \eqref{eq:posterior} nor \eqref{eq:recovery} authorizes inference under an arbitrary or unknown row law. In particular, the same magnitude map can arise under different known experimental protocols.

\section{A control with identical field magnitudes}\label{sec:control}

Take even $L$ and couple two protocols using the same homogeneous marks. Protocol H uses $\eta_{x,y}$. Protocol S uses
\begin{equation}\label{eq:stripes}
\eta'_{x,y}=(-1)^y\eta_{x,y}.
\end{equation}
The second protocol has independent marks with alternating row means. Except at $p=1/2$, its full mark law is not invariant under translation by one row, even though the two-point covariance below is translation invariant. Its physical field satisfies $h'_{x,y}=(-1)^yh_{x,y}$, so the two magnitude arrays agree sample by sample. Both fields have mean zero and covariance
\begin{equation}\label{eq:cov-field}
\begin{split}
\E[h_i h_{i+t}]
={}&\lambda^2(1-\mu^2)\\
&\times(2\one_{\{t=0\}}-\one_{\{t=e_1\}}-\one_{\{t=-e_1\}}).
\end{split}
\end{equation}
Their common structure factor is
$\lambda^2(1-\mu^2)|1-e^{ik_1}|^2$.
This is equality of covariances, not equality of all joint two-site distributions.

For two rows of mutually independent marks with constant respective means $A$ and $B$, set $v_A=1-A^2$ and $v_B=1-B^2$. After summing over horizontal positions, the centered current expansion leaves the cubic terms and diagonal pair terms of the form
$(A-B)(X_aX_d-X_bX_c)/8$.
Orthogonality gives the variance contribution per horizontal position
$v_Av_B(1-AB)/16$. Thus the exact current variance densities are
\begin{equation}\label{eq:stripe-variance}
H_{\rm H}=\frac{(1-\mu^2)^3}{16},\qquad
H_{\rm S}=\frac{(1-\mu^2)^2(1+\mu^2)}{16}.
\end{equation}
Their difference $H_{\rm S}-H_{\rm H}=\mu^2(1-\mu^2)^2/8$ is positive exactly at nonfair bias in $0<p<1$; at $p=1/2$ the widths agree.

\begin{proposition}[Equal magnitudes and two-point covariance; analytic]\label{prop:stripes}
Fix $p\in(0,1)$. Along \eqref{eq:cold-window} with even $L$ and $Lk_2\to\ell>0$, the coupled strict odds satisfy
\begin{equation}\label{eq:stripe-limit}
(B_{\rm H},B_{\rm S})\Rightarrow
\cN(0,\ell^2H_{\rm H})\otimes\cN(0,\ell^2H_{\rm S}).
\end{equation}
\end{proposition}

\begin{proof}
A one-row translation of the underlying homogeneous sample preserves its law and $V_{\rm H}$, but reverses $V_{\rm S}$ after relabeling. Hence their covariance is zero. Every linear combination is a sum of bounded local functions of the same independent marks, with a dependency graph of bounded degree. The joint cumulant argument and \eqref{eq:stripe-variance} give a Gaussian pair with diagonal covariance. For protocol S, row-preserving horizontal reflection cancels the constant and singleton projections of the short-contour remainder; its mixed-difference estimate gives an $L^2$ bound of order $Lu e^{-\beta(E_2+\delta)}$. With $p$ fixed this suffices on the stated scale. The same strict-sector comparison applies to both protocols, and a union bound transfers the pair of current limits to \eqref{eq:stripe-limit}.
\end{proof}

The independence in \eqref{eq:stripe-limit} is unconditional and asymptotic. It is not finite-size independence, and it is not conditional independence given the common magnitude map. This control isolates the role of the full mark law in an unsigned observation problem. Matching a power spectrum, or even a realized magnitude map, does not remove that dependence.

\section{Limits of the conclusions and further retained results}\label{sec:scope}

The thermal scale in this paper concerns strict sector weights in a finite periodic sample. It does not define a dynamical switching time, a domain size, or the distance over which a fixed spin boundary is remembered. No limit here establishes a fixed-temperature infinite-volume coexistence or uniqueness statement.

The order of limits is particularly consequential. The rare Skellam result cools the system while the volume grows and the positive marks become rare. At each fixed sufficiently cold temperature, the retained analysis instead uses finite-strength insertion coefficients. At the first dilution threshold \mbox{$Nr^3\to\tau>0$}, with $r$ the minority mark density, the limiting log odds are a Poisson series with infinitely many jump channels. Dividing that limiting law by $k_2$ and only then cooling gives the symmetric Skellam limit; the two orders of limits are distinct.

Other retained findings use different experiments and require their own presentation. They include higher connected insertion layers; sufficiently-cold mean-square screening of a cubic predictor at slower dilution; an explicit compensated three-mark word with a signed response at every fixed ordered temperature; and deterministic arrays in which an interface reduces the negative-sector cost. The later all-ordered-temperature screening argument establishes local strict-sector indistinguishability and loss of cubic regression signal on its stated dilute diagonals. It does not establish the cold mean-square bound at every ordered temperature. Those results are preserved with assumptions and source locations in the companion deferred-findings note. They are not used to justify Theorem~\ref{thm:conditional}.

For the current paper, three limits remain clear. First, the conditional theorem controls bounded tests rather than moments of the Gibbs log odds. Second, the observation model assumes exact magnitudes and a known independent prior; measurement error and an unknown prior require separate analysis. Third, the asymptotic conclusions do not provide a calibrated finite-size error bar. The fixed-small-torus winding example shows that cooling alone need not suppress winding contamination. It does not establish necessity or sharpness of the specific bounds in \eqref{eq:cold-window}.

\section{Scope of the supplied formal evidence}\label{sec:formal}

Three separately scoped internal Lean packets accompany the research. Their paper-facing Challenge and Solution statements use the literal finite torus, the original independent Bernoulli mark measure, and the strict sums in \eqref{eq:strict}. They cover Theorem~\ref{thm:conditional} and the two conclusions of Theorem~\ref{thm:unconditional}. The conditional packet permits $\ell=0$ and uses the side-indexed cutoff $4\lceil\beta_L^2\rceil<L$. The other two use inverse-temperature-indexed schedules and allow $2\lceil\beta^2\rceil<L$. The rare statement is restricted to $p\to0$.

The supplied Lean 4.36.0 records report separate source, kernel, axiom, and signature checks with pinned mathlib. The conditional result shares proof dependencies with the current-conditioning and varying-bias transfer results. These checks are not independent reconstructions of the whole argument.

A separate Lean 4.36.0 recovery packet checks \eqref{eq:recovery} and vanishing failure for fixed known nonzero $\mu$ from the full unsigned observations. It is not one of the three cold endpoints. The subsequent interpretation in terms of determining $B$ and Corollaries~\ref{cor:joint}--\ref{cor:decision} and Proposition~\ref{prop:stripes} remain analytic. The conditional endpoint does not certify a limiting law for its center, a variance limit for $B$, uniform conditional CDF approximation, or the decision formula.

The historical Lean 4.35.0-rc4 checks concern finite DRE14 snapshots, not a formal build of the selected DRE16 science. They do not establish the later insertion or interfacial asymptotics. The scope map gives exact declarations, archive identities and recorded checks. The contour bridge in Appendix~\ref{app:thermal} is presented analytically; this revision ran no new Lean check.

\par\medskip\noindent \textbf{Lean coverage update (December 2026).} The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000074&version=1}{first Palomar registration} covers the conditional Gaussian limit of Theorem~1, including Eq.~(14). The \href{https://palomar-registry.org/entry.html?id=PALOMAR-2026-12-05-000081&version=1}{second registration} covers both unconditional limits of Theorem~2, the varying-bias Gaussian limit and the rare-mark symmetric Skellam limit. \href{https://github.com/LeanPool/lean-pool/pull/1190}{Merged Lean Pool PR~\#1190} combines these scopes.
\par

\section{Research method, contributions, and availability}\label{sec:contributions}

Mark Gladden designed and supervised the AbPh research workflow at EQP AI and directed its problem selection, prototype development, controls, critical review, formalization, and manuscript preparation. OpenAI models contributed substantively to hypothesis generation, mathematical derivations, proof drafts, code, literature comparisons, internal criticism, formal source development, and writing. The supplied lineage includes iterative criticism and repair; these are internal research controls, not external human peer review.

The author acknowledges the researchers cited where their mechanisms and methods enter, and the contributors to Lean and mathlib. EQP AI provided the research setting and prototype infrastructure. Citation does not imply participation in this work or endorsement of its claims.

This private manuscript is accompanied by editable source, figure data, a claim-to-proof map and references to the retained evidence. It is not an archival release.

\appendix
\section{Cold contour reduction and strict-sector transfer}\label{app:thermal}

This appendix records the analytic estimates behind Lemma~\ref{lem:reduction}. The precise contour convention is important because the short-contour backgrounds are not strict magnetization sectors.

\subsection{Contours, nesting, and long walls}\label{app:contours}

An unsatisfied primal bond corresponds to a dual edge. Group the dual edges by vertex-connected components. A component with perimeter below $R_\beta$ has, under \eqref{eq:cold-window}, a compact plane lift and an unambiguous mod-two pocket. A component of perimeter at least $R_\beta$ is called long. Remove the jumps associated with all short pockets. The remaining long skeleton is a realizable coboundary and admits two opposite background spin configurations. A single winding component need not bound a pocket, so no flux is assigned to its torus interior.

For any spin configuration, discrete integration by parts gives
\begin{equation}\label{eq:flux}
\sum_i h_i\sigma_i
=\lambda\sum_i\eta_i(\sigma_i-\sigma_{i+e_1}).
\end{equation}
For a realizable long skeleton $S$ and one of its two background spin fields $s$, the contribution on the actual jump bonds of $S$ has field magnitude at most $2\lambda|S|$. Short pockets can surround and reverse these jumps. We therefore extract the positive upper bound before summing over the short families:
\begin{equation}\label{eq:skeleton-bound}
W(S,s)\le e^{-2\beta(J-\lambda)|S|}\,\Xi_S(s).
\end{equation}
Here $W(S,s)$ is the normalized weight of the actual spin family, and $\Xi_S(s)>0$ is the remaining real short-family sum, with contours touching $S$ excluded and local exterior signs supplied by $s$. For $S=\varnothing$ the representation is exact and gives \eqref{eq:empty-family}. Equation~\eqref{eq:skeleton-bound} is not an exact factorization of a nonempty skeleton's energy independently of its short pockets.

The real short-family sum has an exact two-color expansion. For $p=|\gamma|$, $\Phi_\gamma=\sum_{D_\gamma}h_i$, and the exterior sign $s(\gamma)$ from the long background, the activities are
\begin{align*}
w_0(\gamma)&=e^{-2\beta Jp}\cosh(2\beta\Phi_\gamma),\\
w_1(\gamma)&=-s(\gamma)e^{-2\beta Jp}\sinh(2\beta\Phi_\gamma).
\end{align*}
Touching contours, including duplicate occurrences, have pair factor zero. For disjoint contours, one surrounds another if the inner boundary lies in the outer contour's mod-two pocket. The factor is $-1$ when one surrounds an odd-colored one, and $+1$ otherwise. Summing the colors restores every short nesting sign. In Mayer notation the pair factor is $1+\zeta$, so $\zeta\in\{-1,-2,0\}$ and $|1+\zeta|\le1$. Nesting can cost $|\zeta|=2$; it is included in the following bound.

For a fixed contour of perimeter $p$, the number of interacting partners of perimeter $p'$ is at most
$C\{p^2+p+(1+p')^2\}c_0^{p'}$.
The two activity magnitudes are bounded by $e^{-\beta\underline E_\gamma}$. With perimeter enhancement $e^{4p'}$ and majorant $a(\gamma)=p$, the required weighted criterion is
\begin{equation}\label{eq:cluster-criterion}
\sum_{\gamma',d'}|\zeta((\gamma,d),(\gamma',d'))|
e^{4p'}|w_{d'}(\gamma')|e^{p'}\le p.
\end{equation}
The partner count and the positive energy margin bound the left side by $C(p^2+1)e^{-b\beta}$ for some $b>0$. Dividing by $p$ and using $p<R_\beta=O(\beta^2)$ proves the criterion eventually. Ueltschi's Theorem~1, (3)--(4), then gives the absolute rooted bound~\cite{ueltschi2004}; finite volume supplies its integrability condition. Restrictions of allowed contours and background signs preserve this majorant. Finite differences use activity values at their corners and never divide by a possibly zero odd activity.

\subsection{The first surviving coefficient}\label{app:coefficient}

The one-occurrence contribution of a contour to
$F=\log\Xi_+-\log\Xi_-$ is
$-2e^{-2\beta Jp}\sinh(2\beta\Phi_\gamma)$.
For a singleton, $\Phi_\gamma=h_i$ and the total cancels by periodicity. A horizontal domino at $(x,y),(x+1,y)$ has flux $\lambda(\eta_{x+1,y}-\eta_{x-1,y})$. For binary $r,s$,
\[
\sinh(2\beta\lambda(r-s))=\tfrac12\sinh(4\beta\lambda)(r-s),
\]
so its translated sum also telescopes to zero. A vertical domino has flux $\lambda(c+d-a-b)$. On each adjacent row pair, regard the column sum of the two marks as a three-level sequence with values $-2,0,2$. Its total increment on the periodic row is zero. Subtracting the intermediate-step contribution from the full-span contribution gives exactly
\[
2e^{-12\beta J}
\{\sinh(8\beta\lambda)-2\sinh(4\beta\lambda)\}\,V_L.
\]
This identifies the current and its normalization without treating different domino occurrences as independent.

\subsection{Mixed differences of the omitted terms}\label{app:mixed}

Put $G=F-k_2V_L$, and let $\Delta_I$ be the product of coordinate differences obtained by setting the Bernoulli marks $z_i$ to one minus setting them to zero. For $1\le |I|\le3$ and $i\in I$, the rooted expansion gives
\begin{equation}\label{eq:mixed-bound}
\begin{split}
\sup|\Delta_I G|
\le{}& Ce^{-\beta(E_2+\delta)}\\
&\times e^{-c\max_{j\in I}\operatorname{dist}_{\Lambda_L}(i,j)}.
\end{split}
\end{equation}
Here and below the constants may depend on $J,\lambda,K_0$, but not on $p$ or $L$.

For completeness, a nonzero mixed difference requires every marked bond in $I$ to occur in a cut-bond support of the contour tuple. Mark one occurrence meeting $i$ in an ordered $n$-tuple; its at most $n$ choices convert $1/n!$ into the rooted factorial $1/(n-1)!$. Connectivity through touching or nesting rectangles implies that total perimeter bounds the largest distance from $i$ to a site of $I$. Reserving an exponential perimeter factor yields the spatial decay in \eqref{eq:mixed-bound}.

The thermal gap is also uniform. Let $E_1=8J-4\lambda$. Since $2E_1-E_2=4J$, choose $a_0$ with $E_2/2<a_0<E_1$. Inflate each contour activity by $e^{\beta a_0}$. The inequalities $\underline E_\gamma\ge E_1$ and $\underline E_\gamma\ge2(J-\lambda)p$ give $\underline E_\gamma-a_0\ge\varepsilon_0+\varepsilon_1p$ with both constants positive. The partner sum in \eqref{eq:cluster-criterion}, now for inflated activities, is at most $C(p^2+1)e^{-\beta\varepsilon_0}$ after retaining perimeter slack; $CR_\beta e^{-\beta\varepsilon_0}\to0$ verifies it uniformly. Removing the inflation from a term with at least two occurrences gives $e^{-2\beta a_0}$, strictly smaller than the retained scale. After the exact horizontal-domino cancellation, the omitted single occurrences have perimeter at least eight and cost at least $E_2+4(J-\lambda)$. A small part of these gaps pays for roots and spatial reach. Each finite difference uses at most $2^{|I|}$ corners, so it costs only a fixed factor.

Spatial reflection makes $G$ orthogonal to every product character of degree below three, by the argument of Proposition~\ref{prop:symmetry}. The exact product-basis identity is
\begin{equation}\label{eq:difference-identity}
\sum_{S\supseteq I}|\widehat G(S)|^2
=u^{|I|}\E_p|\Delta_I G|^2.
\end{equation}
Summing \eqref{eq:difference-identity} over three-site sets counts every nonzero squared coefficient at least once. The spatial decay in \eqref{eq:mixed-bound} has a summable square over the two relative displacements. Hence
$\E_pG^2\le CL^2u^3e^{-2\beta(E_2+\delta)}$,
which is \eqref{eq:remainder}. At $p=0,1$ both the current and the phase difference vanish, so the bound extends to the endpoints.

\subsection{Suppression of nonempty long skeletons}\label{app:long}

Share each homogeneous cluster log weight among its occurrences and then equally among the incident sites on each pocket boundary. This explicit isometry-equivariant rule gives localized pressure densities $q_{\pm,x}$ summing to $\log\Xi_\pm$. Write $Q_x=q_{+,x}-q_{-,x}$. The horizontal physical-site reflection $(z_1,z_2)\mapsto(2x_1-z_1,z_2)$, with mark reflection $(i_1,i_2)\mapsto(2x_1-1-i_1,i_2)$, fixes $x$ and exchanges the two pressure shares. It preserves independent row-constant priors, so $\E_pQ_x=0$, also for the striped protocol. The homogeneous-bias formal source alternatively averages an anchored decomposition over all translation origins; its expectation is spatially constant, which suffices after removal of the zero mode. In either construction, the rooted expansion gives
\[
\operatorname{osc}_iQ_x
\le Ce^{-a\beta}e^{-c\operatorname{dist}(i,x)}
\quad (0<a<E_1).
\]
On the two-dimensional torus the squared $\ell^2$ row norm of the mean-zero inverse-gradient kernel is $O(\log L)$, by the finite Fourier sum with the zero mode removed. Solve $\operatorname{div}H=Q-\bar Q$ using this kernel. The influence envelope above is summable; Young's convolution inequality therefore bounds the squared coordinate-oscillation norm of each edge value by $Ce^{-2a\beta}\log L$. Bounded differences and a union bound over $O(L^2)$ edges give one event $\mathcal G_{\beta,L}$, with $\Prob_p(\mathcal G_{\beta,L}^c)\le CL^{-3}$, on which
\begin{equation}\label{eq:primitive}
\norm{H}_\infty\le Ce^{-a\beta}\log L=o(1).
\end{equation}
This is where the logarithmic volume window is used.

For any background $s$, put $D=\{x:s(x)=+1\}$ and $\alpha=|D|/N$. The exact sign-area identity is
\begin{equation}\label{eq:area-identity}
\begin{split}
\sum_xq_{s(x),x}
-\alpha\log\Xi_+-(1-\alpha)\log\Xi_-
=\sum_{x\in D}(Q_x-\bar Q).
\end{split}
\end{equation}
Summation by parts bounds the right side by $|S|\|H\|_\infty$. The two pressure expansions can differ at an anchor $x$ only if an occurrence is forbidden for touching $S$ or sees a background sign different from $s(x)$. The connected bounding rectangles of such an interacting cluster span at least $\operatorname{dist}(x,S)-O(1)$; literal contact is not required. The enhanced rooted bound is then $Ce^{-a\beta}e^{-c\operatorname{dist}(x,S)}$ per anchor. Summing over $x$ and majorizing by a sum of exponential tails over the edges of $S$ gives
\[
\left|\log\Xi_S(s)-\sum_xq_{s(x),x}\right|
\le Ce^{-a\beta}|S|.
\]
Both estimates hold for every realizable $S$ on the same event; no union over all skeletons is taken. The convex combination is at most $\log(\Xi_++\Xi_-)$, independently of the global phase preference. Combining this fact with \eqref{eq:skeleton-bound} and counting connected skeleton components bounds the long-wall weight relative to $\Xi_++\Xi_-$ by
\begin{equation}\label{eq:long-error}
2\left\{\exp\!\left[
N\sum_{p\ge R_\beta}c_0^p
e^{-[2\beta(J-\lambda)-o(1)]p}
\right]-1\right\}.
\end{equation}
It is at most $e^{-c\beta^3}$ eventually. The estimate treats the entire long skeleton, including winding components.

\subsection{Wrong signs and ties inside an empty family}\label{app:strict}

Even an empty-long-wall family can have the wrong total magnetization. Such a configuration, or a tie, requires total short-pocket area at least $N/2$, counting overlaps. For a contour of perimeter $p<R_\beta$, its pocket area is at most $C_0p^2\le C_0R_\beta p$. Thus the total short perimeter is at least $N/(2C_0R_\beta)$.

The actual family weight, before any signed expansion, is bounded by the product of $e^{-2\beta(J-\lambda)p}$ over its walls, by \eqref{eq:flux}. Spend half of this cost on the required total perimeter and discard compatibility when summing the remaining factors. Because the empty family includes the uniform spin configuration, the resulting wrong-sign or tie probability is at most
\begin{equation}\label{eq:wrong-error}
\exp\!\left[
-\frac{\beta(J-\lambda)N}{2C_0R_\beta}
+N\sum_{p\ge4}c_0^pe^{-\beta(J-\lambda)p}
\right]
\le e^{-c\beta N/R_\beta}.
\end{equation}
Let $\epsilon_{\beta,L}=C e^{-c\beta^3}+C e^{-c\beta N/R_\beta}$. Since $L>4R_\beta$ and $R_\beta\sim\beta^2$, one has $\beta N/R_\beta\ge c'\beta^3$ eventually. Together with \eqref{eq:activation}, this gives $\epsilon_{\beta,L}=o(k_2^a)$ for every fixed $a>0$.

On $\mathcal G_{\beta,L}$ the positive-weight comparisons give
\begin{equation}\label{eq:sector-probability-error}
\begin{split}
&|\mu_{\beta,\eta}(M>0)-\logistic(F)|\\
&\quad+|\mu_{\beta,\eta}(M<0)-(1-\logistic(F))|\\
&\quad+\mu_{\beta,\eta}(M=0)\le C\epsilon_{\beta,L}.
\end{split}
\end{equation}
If $|F|\le A$, both reference probabilities are bounded below by $(1+e^A)^{-1}$. For sufficiently small error the logarithm is Lipschitz on the resulting interval, and $|B-F|\le C_A\epsilon_{\beta,L}$. Consequently, for fixed $A,a,\eta>0$ and all sufficiently large scale parameters,
\[
\Prob_p(|B-F|>\eta k_2^a)
\le\Prob_p(\mathcal G_{\beta,L}^c)+\Prob_p(|F|>A).
\]
The first term tends to zero. Taking the scale limit and then $A\to\infty$ under tightness proves \eqref{eq:strict-transfer}. The exceptional probability need not be $o(k_2^a)$, and this argument gives no moment bound for $B$.

\section{Finite checks and reproduction boundaries}\label{app:checks}

The supplied DRE9 finite record enumerates all $2^{16}$ mark configurations on a $4\times4$ torus and all their magnitude fibers. It checks the exact linear row-current representation and conditional current mean and variance. A separate exact spin enumeration on one orientation fiber demonstrates winding contamination at a very low temperature when the torus remains fixed and small. These records support the finite algebra and illustrate winding contamination at fixed small size. They establish neither the sharpness of the cold-window assumptions nor the asymptotic contour estimates.

The accompanying scripts and formula plot document finite algebra and numerical evaluations of stated formulas, not new asymptotic evidence. The claim map distinguishes the analytic conclusions, the separately scoped formal statements, and the historical checks.

\bibliographystyle{unsrtnat}
\begingroup
\raggedright
\interlinepenalty=10000 
\bibliography{references}
\endgroup
\end{document}